\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{^{\mathsf T}}
\title{A certified linearly stable seven-planet resonant chain\\in a conservative first post-Newtonian model}
\author{Will Strinz\thanks{ORCID: \href{https://orcid.org/0009-0007-7682-8284}{0009-0007-7682-8284}.}}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We validate a collision-free planar relative periodic orbit of the conservative eight-body ADM first post-Newtonian Hamiltonian at a specified rational parameter point. The seven planetary windings are \(24:15:9:6:4:3:2\). The return derivative on a 36-dimensional fixed-energy and fixed-angular-momentum reduced section is power bounded: the planar block has twelve simple elliptic mode pairs and the vertical block has six. The proof combines validated multiple shooting, an omitted-equation argument using the conserved quantities, and two interval stability tests. A positive invariant metric certifies bounded powers in the vertical block. The parameters are inspired by TRAPPIST-1, but the theorem is about the specified model and does not identify or constrain the observed trajectory.
\end{abstract}

\section{Setting and result}
Periodic-orbit families serve as organizing centers for resonant planetary dynamics. Antoniadou and Voyatzis compute and analyze families for three planets in a planar four-body model \cite{antoniadou}. Ormel, Yi and Huang use resonant fixed-point orbits as constrained fits to exoplanet data \cite{ormel}. Kapela and Zgliczy\'nski validated planar choreographies \cite{kapz}; Kapela and Sim\'o later certified linear stability of the Eight restricted to planar, zero-angular-momentum motions \cite{kaps2007}. Calleja et al.\ validate spatial Newtonian choreographies with up to nine bodies using different symmetries and a Fourier formulation \cite{calleja}. Here the object is a seven-planet chain with unequal masses, and the aim is a certified orbit and reduced spatial linear stability at one fixed parameter point.

Work in dimensionless units with \(G=m_0=1\), where body \(0\) is the star. Write \(q_i,p_i\) for barycentric positions and canonical momenta, \(w_i=p_i/m_i\), \(r_{ij}=|q_i-q_j|\), \(n_{ij}=(q_i-q_j)/r_{ij}\), and \(U_i=\sum_{j\ne i}m_j/r_{ij}\). Use the exact Hamiltonian \(H=H_{\mathrm N}+\epsilon H_1\) specified by (cf.~\cite{ohta} and \cite[Eq.~(3)]{heinze})
\begin{align*}
H_{\mathrm N}&=\tfrac12\sum_i m_i|w_i|^2-\sum_{i<j}m_i m_j/r_{ij},\\
H_1&=-\tfrac18\sum_i m_i|w_i|^4+\tfrac12\sum_i m_i U_i^2\\
&\quad-\sum_{i<j}\frac{m_i m_j}{4r_{ij}}
\left[6(|w_i|^2+|w_j|^2)-14\,w_i\cdot w_j
 -2(n_{ij}\cdot w_i)(n_{ij}\cdot w_j)\right].
\end{align*}
The truncation is the model: no higher-order term, tide, or radiation reaction is treated as a perturbation in the proof. Let \(R_\theta\) denote the active rotation about the \(z\)-axis, and \(\Phi_t\) the flow after translation reduction.

\begin{theorem}\label{thm:main}
Use the masses and scale
\[
 \begin{gathered}
 (m_1,\ldots,m_7)=10^{-9}(45125,43311,13073,23293,35082,44521,10983),\\
 \epsilon=\frac{7685460044558712}{10^{23}}.
 \end{gathered}
\]
Set \(u=-8148471027/34359738368\) and \(\theta=2\arctan u\). There exist a collision-free planar point \(x_*\) and a period \(T\) such that
\(\Phi_T(x_*)=R_\theta x_*\).
The positional angle lift of planet \(i\) advances by \(2\pi k_i+\theta\), where \(k=(24,15,9,6,4,3,2)\). The exact period satisfies \(|T-T_0|<10^{-12}\), where \(T_0\) is the rational specified in Appendix~\ref{app:data} (approximately \(150.44150084039632\)).

After fixing energy and the angular-momentum vector and reducing the corresponding return by time and axial rotation, the return derivative has a 24-dimensional planar and a 12-dimensional vertical block. The blocks have respectively twelve and six elliptic conjugate pairs, simple within each block, with common positive Krein sign in the convention \(v^*(\ii\Omega)v\) on upper-half-plane eigenvectors. In particular the reduced spatial return derivative is power bounded.
\end{theorem}

In democratic heliocentric coordinates \(Q_i=q_i-q_0\) the conjugate momenta are \(p_i\) in the zero-total-momentum frame. The shooting data instead store \(v_i=w_i-w_0\). This is a momentum proxy, not the physical post-Newtonian velocity \(\dot Q_i\). Writing \(M=\sum_{i=0}^7m_i\), inversion gives \(w_i=v_i-M^{-1}\sum_{j=1}^7m_jv_j\). The symplectic matrix in the stored coordinates has upper-right block \(B\otimes I_d\), lower-left block \(-B\otimes I_d\), and zero diagonal blocks, where \(B=\operatorname{diag}(m)-mm\T/M\) and \(m=(m_1,\ldots,m_7)\T\). Here \(d=2\) or \(3\); the form follows directly by pulling back \(\sum_i dQ_i\wedge dp_i\).

\section{Existence and winding}
Use 72 panels of common length \(T/72\). Let \(x_j\in\R^{28}\) be the planar knot in the proxy coordinates, with \(j=0,\ldots,71\). At \(x_0\) fix the zero-based positions \(0,1,5\) to \(1,0,3707052280987/1953125000000\), respectively. The residuals are \(\Phi_{T/72}(x_j)-x_{j+1}\) for \(j<71\) and \(R_{-\theta}\Phi_{T/72}(x_{71})-x_0\) on the 26 retained final rows (omit zero-based rows 15 and 17). The unknowns are 25 first-knot coordinates, 71 full knots and the period, for a square system of size \(2014\).

Let \(F\) be that system, \(c\) the rational shooting center, and \(A\) the fixed nonsingular linear preconditioner. The witness defines \(A\) by inverting an approximate multiple-shooting Jacobian: eliminate intermediate variables by the block recurrence and invert the 26-dimensional retained boundary system. The bound \(Z<1\) below implies invertibility of \(A\,DF\), and hence of both factors. With \(G(x)=x-AF(x)\), on the closed max-norm ball \(\mathcal B_\rho(c)\) it suffices to bound
\[
 Y\ge\|AF(c)\|_\infty,\quad
 Z\ge\sup_{x\in\mathcal B_\rho(c)}\|I-A\,DF(x)\|_\infty,\quad
 Y+\rho Z<\rho,\quad Z<1.
\]
The inequalities imply a strict self-map and contraction, and nonsingularity of \(A\) turns the fixed point of \(G\) into a zero of \(F\). The point IVP enclosures bound the residual, while the regional tangent enclosures, including the period column, bound \(DF\). The interval computation retains the shared period column and takes row sums of the other block errors after transporting with the same fixed inverse. The replay gives, with outward rounding,
\[
 \rho=10^{-12},\qquad Y<3.940\times10^{-13},\qquad Z<0.234892.
\]
In particular \(Y+\rho Z<0.628892\rho\).

\begin{lemma}[Restoration of omitted equations]
At the validated reduced root the two omitted final momentum rows vanish.
\end{lemma}
\begin{proof}
The rotated endpoint and initial point already coincide on every retained coordinate. They have the same energy and axial angular momentum, both conserved by the flow and invariant under axial rotation. With the retained coordinates fixed, integrate the derivative of \((H,J_z)\) in the two omitted coordinates along the segment between these two points. The resulting \(2\times2\) matrix multiplies the omitted-coordinate difference to zero. Each entry belongs to the verified interval derivative hull; the determinant of that interval matrix is strictly negative (upper bound below \(-5\times10^{-10}\)). Thus the matrix is nonsingular and the omitted-component difference is zero.
\end{proof}

On all 72 panels, all 28 pairwise distances, including distances to the star, are \(>1/4\). Each angle increment is enclosed through substeps with a common branch on the corresponding position tube, so addition introduces no hidden branch jumps. After subtracting \(\theta\) and dividing by \(2\pi\), each total is enclosed in the corresponding interval \((k_i-1/2,k_i+1/2)\). Closure forces the quotient to be an integer. This proves the winding and collision assertions.

\section{Symmetry reduction}
Translation reduction leaves 42 spatial dimensions. Fixing the angular-momentum vector and quotienting axial rotation leaves 38; fixing energy and taking a time section leaves 36. Equatorial reflection preserves the flow and the closing rotation and gives the even/odd splitting at the planar orbit.

Let \(\Omega\) denote the symplectic matrix in whichever reduced coordinates are in use. In the 28-dimensional even sector put \(N=(X_H,X_{J_z})\). At the validated orbit the two columns are independent, as checked by the slice minor; the common tangent level \(\ker(dH,dJ_z)\) equals their symplectic orthogonal. Since the generating integrals commute, this subspace has radical exactly \(\operatorname{im}N\). Selecting a complement \(E\) and a projecting left inverse \(L\) gives the induced derivative \(L\,D(R_{-\theta}\Phi_T)E\). The stored bounds likewise verify invertibility of the minor used to solve for the energy/momentum constraints. Changing the return time or axial phase changes a representative only in \(\operatorname{im}N\), so the fixed-time quotient derivative suffices for this linear statement.

The 14-dimensional odd sector is different. The tilt generators \(X_{J_x},X_{J_y}\) span a nondegenerate symplectic plane because their symplectic pairing equals \(J_z\) up to sign and \(J_z\ne0\). Its orthogonal is precisely the linear constraint \(\delta J_x=\delta J_y=0\). The derivative transports this plane and its complement (not necessarily each individual generator). The implementation uses a coordinate chart for the quotient by the tilt plane: its projection eliminates the vertical position components \(z_2,z_6\) (planets numbered 1--7). Lifting from the remaining coordinates to the symplectic complement supplies the pulled-back form. Source and target charts at successive knots give the vertical matrices. The closing axial rotation leaves the vertical position and momentum components unchanged, while the tilt-generator basis transforms. Fixing that convention is necessary to close the vertical product.

\section{Validated products and spectrum}
For local matrices \(A_j\) in the interval enclosures, choose reference matrices \(B_j\), define \(P_j=B_j\cdots B_1\) and \(Q_j=A_j\cdots A_1\), with \(P_0=Q_0=I\). Variation of constants gives the exact identity
\[
 Q_j-P_j=\sum_{i=1}^j P_jP_i^{-1}(A_i-B_i)Q_{i-1}.
\]
When the reference prefixes are invertible, successive bounds for \(Q_{i-1}-P_{i-1}\) yield outward componentwise error bounds. In the planar calculation the terms with just one local error are retained as matrices and terms with two or more are bounded after left and right transformations. The vertical calculation uses transported error bounds, with independent alternative product enclosures as cross-checks. These procedures avoid relying on repeated plain interval products as the principal estimate.

For the planar block \(M_P\), transform the interval return by an invertible complex proposal basis. Write the transformed matrix as a diagonal of dyadic centers plus an enclosed defect. A positive diagonal scaling bounds the row sums by disk radii. The disks are pairwise disjoint and the path obtained by scaling the defect from zero to one stays in those disks, so each contains exactly one eigenvalue counted with multiplicity. The rational audit additionally checks that every disk is nonreal and that its reciprocal-conjugate image cannot meet any other disk. Since \(M_P\) is exactly symplectic, \(\lambda\mapsto1/\bar\lambda\) preserves its spectrum. Each simple root must therefore have unit modulus. Complementary-component bounds on the isolated eigenvectors give twelve positive upper-half-plane Krein signatures. This uses an outward comparison inequality for the complementary linear solve, not just floating eigenvectors.

\begin{lemma}[Invariant metric test]
If \(M\) is real symplectic for a constant form \(\Omega\), then
\(K=\Omega M-M\T\Omega\) is symmetric and satisfies \(M\T K M=K\).
If \(K>0\), \(M\) has bounded integer powers and semisimple unit-circle spectrum.
\end{lemma}
\begin{proof}
Skew symmetry of \(\Omega\) gives symmetry of \(K\); \(M\T\Omega M=\Omega\) gives the invariance identity. For positive \(K\), conjugation by \(K^{1/2}\) makes \(M\) orthogonal. Also, if \(Mv=\lambda v\) with \(|\lambda|=1\), then \(v^*Kv=2\operatorname{Im}(\lambda)\,v^*(\ii\Omega)v\).
\end{proof}
In the vertical block, in a verified invertible frame \(S\), the replay gives
\[
 0.9996 I < S\T K S < 1.0004 I.
\]
These bounds are strict outward relaxations of entrywise interval row bounds. Independent disk isolation counts the six simple vertical pairs. The positive metric yields the sign statement and bounded powers. The planar block is diagonalizable with unit-circle eigenvalues by its isolation result. The direct sum then gives Theorem~\ref{thm:main}; it does not require cross-block disk separation. The vertical metric certificate gives \(\|M_V^n\|_2<63.43\) for integer \(n\) in the specified return chart. This does not bound unreduced all-phase physical perturbations.

\section{Interpretation and reproducibility}
The mass point adds \(10^{-9}(-835,-429,103,163,332,341,103)\), in order b--h, to rounded nominal mass ratios derived from Agol et al.~\cite{agol}. These are model parameters retained from the numerical search for the resonant orbit, not a posterior draw or a joint observational confidence region. The unit map is \(\epsilon=GM_\star/(c^2 L)\); for \(M_\star=0.0898\,M_\odot\) this corresponds to \(L\simeq0.01153\,\mathrm{au}\), approximately the orbital scale of planet b. The approximation isolates the leading conservative relativistic correction; it is not a complete precession model and does not bound tides or other omitted physics. A necessary condition for this winding family is that the vector of mean inertial \emph{positional} angular frequencies lies in \(\operatorname{span}\{k,\mathbf1\}\), since \(\bar n_i=(2\pi k_i+\theta)/T\). That does not force equal unwrapped apsidal frequencies, which can differ by eccentricity-vector winding. Teyssandier, Libert and Agol analyze frequencies of timing-posterior trajectories \cite{teyssandier}; it would take a separate observational comparison to connect this certificate to those data. No nonlinear stability claim is made here.

\paragraph{Validated integration.} The local integrator uses outward-rounded Arb ball arithmetic to compute time-Taylor coefficients and to enclose the flow and first variational equations. A strict first-order Picard inclusion bounds the solution on each substep; the time-Taylor remainder is evaluated over that whole-step enclosure. Forward differentiation of the vector field supplies the variational equations. Where reflection enforces exact zeros, those zeros are retained consistently with the validation checks. For example, the planar tangent tapes record Taylor remainder orders 14 and 16 with 64 and 96 substeps, respectively. The local integration kernels use 180-bit Arb precision; the replay also uses higher precision in several algebraic checks.

The computational evidence is structured as three levels: final exact angle enumeration (a separate order-four diagnostic, not required for the linear theorem); reconstruction of the existence, winding and linear bounds from pinned interval tapes; and generation of the validated local ODE enclosures. The second level checks the reductions and outward inequalities on their input enclosures. A hash identifies a specific enclosure and does not prove its validity. The trust base includes the published formulas, validating kernels, the interval arithmetic library and the correspondence between tape inputs and the specified orbit. A separate AI-assisted review rechecked the tape-based existence and both linear blocks and freshly re-integrated one vertical closing-panel tangent column using the supplied validating integrator. This is not an independent interval ODE implementation or a full fresh run of the IVP corpus. The \texttt{E36}, \texttt{E38} and \texttt{E42} labels in the companion evidence refer to existence/closure, planar stability and vertical stability, respectively. For staged computer-assisted verification of a different orbit class and nonlinear conclusion, see Kapela and Sim\'o \cite{kapela} and their executable companion.

\paragraph{Computational companion.} The versioned computational companion is archived at \href{https://doi.org/10.5281/zenodo.24704956}{doi:10.5281/zenodo.24704956} (v1.0.1). Replay instructions are also available at the corresponding \href{https://github.com/wstrinz/trappist-1-linear-companion/tree/v1.0.1}{GitHub tag}.

\paragraph{AI assistance.}
AI tools substantially assisted research, implementation, manuscript preparation, and replay review. Review by an AI tool is not peer review. The computer-assisted claim is supported by the mathematical argument and computational evidence described above.

\appendix
\section{Exact shooting period center}\label{app:data}
For readability the digits below are broken in groups of at most 55. Concatenate the lines within each group of numbers; \(T_0\) is the numerator divided by the denominator. The exact initial and intermediate knot centers and other tape metadata are recorded in the companion evidence.
\begin{verbatim}
numerator:
4762720870537166581928629708031736857742424441505723439
4686925133859308091846624263001829390258807868297811715
7722116347618586943979279624039720250577378989230140797
842035273307546458433754461
denominator:
3165829138855738035974432269051484032449681268495511550
9000071179890844813636078997800499335839109758668501942
5300658354369747243912641548758459078530423254933256668
3503348940800000000000000
\end{verbatim}

\end{document}